\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\C}{\mathbb C}

\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the fifty-sixth paper in the series \emph{Complex Geometry of Integers}.}
\newcommand{\HH}{\mathcal H}
\newcommand{\KK}{\mathcal K}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\nt}{n_+}
\newcommand{\wk}{\prec_{\mathrm w}}
\newcommand{\KF}[1]{\lVert#1\rVert_{(k)}}
\hypersetup{pdftitle={CGI 56 — Sharp Commutator Bounds for All Operator Monotone Functions and All Ky Fan Sums}}
\title[CGI 56 --- Sharp commutator bounds]{CGI 56 --- Sharp Commutator Bounds for All\\
Operator Monotone Functions and All Ky Fan Sums}
\begin{document}
\begin{abstract}
Let \(A,B\) be bounded positive operators and let \(X\) be a contraction.
For every continuous nonnegative operator monotone function \(f\) on
the nonnegative half-line, the first \(k\) approximation numbers of
\(f(A)X-Xf(B)\) have sum at most
\[
 \sum_{j=1}^k \bigl[f(s_j(AX-XB))-f(0)\bigr].
\]
The sharp form accounts for both the norm of \(X\) and a common spectral
lower bound and proves Lazarevi\'c's weak majorization conjecture. For the kernels \(x/(1+zx)\) we prove a product
inequality throughout the closed right half-plane. A congruence
depending on a singular value threshold gives individual inequalities
on the imaginary axis. The maximum modulus principle then applies to
determinants of finite compressions. Two examples delimit the product
and individual inequalities.
\end{abstract}
\maketitle

\section{The inequality}

\noindent\textit{What the second singular value adds.}
Let \(f(x)=x/(1+x)\) and take
\[
 A=\operatorname{diag}(4,0),\qquad B=\operatorname{diag}(1/3,0),
 \qquad X=\begin{pmatrix}0&1\\3/4&0\end{pmatrix}.
\]
Here \(\|X\|=1\). Direct multiplication gives
\[
 AX-XB=\begin{pmatrix}0&4\\-1/4&0\end{pmatrix},\qquad
 f(A)X-Xf(B)=\begin{pmatrix}0&4/5\\-3/16&0\end{pmatrix}.
\]
The operator norm bound \(f(4)=4/5\) alone gives \(8/5\) as an upper
bound for the sum of the two output singular values.
Theorem~\ref{main} uses both input singular values and gives
\(f(4)+f(1/4)=1\). The actual sum is \(4/5+3/16=79/80\).
The upper bound thus falls by \(37.5\%\) in this example.
Section~\ref{limits} shows why one cannot in general bound each
singular value separately by the same rule.

For a bounded operator \(T\) between complex Hilbert spaces write
\[
 s_j(T)=\inf_{\operatorname{rank} L<j}\|T-L\|,
 \qquad \KF{T}=\sum_{j=1}^k s_j(T).
\]
For compact \(T\) these are the singular values in decreasing order
and their Ky Fan sums. We append zeros after a finite rank.
The notation \(S\wk T\) means that
\(\KF{S}\le\KF{T}\) for every positive integer \(k\).

\begin{thm}\label{main}
Let \(A\) on \(\HH\) and \(B\) on \(\KK\) be bounded self-adjoint
operators with \(A,B\ge aI\), where \(a\ge0\).
Let \(X:\KK\to\HH\) be bounded with \(\nu=\|X\|>0\).
For every continuous operator monotone function
\(f:[0,\infty)\to[0,\infty)\) and every \(k\ge1\),
\begin{equation}\label{mainineq}
 \KF{f(A)X-Xf(B)}
 \le \nu\sum_{j=1}^k
 \left[f\left(a+\frac{s_j(AX-XB)}{\nu}\right)-f(a)\right].
\end{equation}
The constant one is sharp for each \(k\) and each nonconstant \(f\).
\end{thm}

Taking \(A=(a+d)I_k,\ B=aI_k,\ X=\nu I_k\) gives equality for
every \(d>0\). With \(F(x)=f(a+x)-f(a)\), the right side of
\eqref{mainineq} is the Ky Fan sum of
\(\nu F(|AX-XB|/\nu)\). Indeed \(F\) is either identically zero or
strictly increasing by the integral representation in
Section~\ref{integrate}, and spectral projections give this description
even for noncompact operators.

Colbrook \cite[Eq.~(897.12)]{C} proved the operator norm inequality.
Translation by \(aI\) gives \eqref{mainineq} for \(k=1\).
Lazarevi\'c \cite{L} proved weak majorization for fractional powers
and logarithms, formulated the general conjecture
\cite[Conjecture~6.1]{L}, and reduced it to a rational matrix
inequality \cite[Proposition~6.2]{L}. His Proposition~6.3 proves
that inequality for \(t\|AX-XB\|\le1\) in the reduction.
The preprint \cite[Section~6.1]{A} also discusses the general
partial sums and treats special functions.
Theorem~\ref{main} proves Lazarevi\'c's Conjecture~6.1. We give a direct
proof for two Hilbert spaces of arbitrary dimension.

For matrices and \(\nu\le1\), concavity gives
\(\nu[f(d/\nu)-f(0)]\le f(d)-f(0)\). Thus, with \(a=0\),
\[
 |f(A)X-Xf(B)|\wk f(|AX-XB|)-f(0)I .
\]
By Ky Fan dominance this implies the matrix inequality in
Herrera's Conjecture~1.8 \cite{H} for the continuous functions
above and every unitarily invariant norm. The case \(X=0\) is immediate.
Here \(f\) acts on the operator absolute value. Herrera's
Conjecture~1.9 applies \(f\) to a norm and is a separate question.

\subsection*{A product inequality}
For the next theorem take \(A,B\ge0\) and \(\|X\|\le1\). Write
\[
 D=AX-XB,\qquad d_j=s_j(D),\qquad
 g_z(x)=\frac{x}{1+zx}\quad(\Rea z\ge0).
\]
Multiplication on the left by \(I+zA\) and on the right by \(I+zB\)
gives
\begin{equation}\label{Y}
 Y_z:=g_z(A)X-Xg_z(B)=(I+zA)^{-1}D(I+zB)^{-1}.
\end{equation}
\begin{thm}\label{product}
For real \(y\), every \(j\ge1\) satisfies
\begin{equation}\label{term}
 s_j(Y_{\ii y})\le\frac{d_j}{\sqrt{1+y^2d_j^2}} .
\end{equation}
For every \(\Rea z\ge0\) and \(k\ge1\),
\begin{equation}\label{prod}
 \prod_{j=1}^k s_j(Y_z)\le
 \prod_{j=1}^k \frac{d_j}{|1+zd_j|}.
\end{equation}
\end{thm}
A single threshold comparison proves \eqref{term}.
To get \eqref{prod} we hold the compressing frames fixed as \(z\)
varies. Only after applying the maximum modulus principle do we
take the supremum over the frames. Section~\ref{limits} gives a
\(2\times2\) obstruction to continuing \eqref{term} to \(z=1\).

\section{A congruence at each threshold}

\begin{lem}\label{cong}
Suppose \(N\ge0\) is bounded, \(K^*=-K,\ \|K\|\le1\),
and \(H=NK-KN\). Let \(c>1,\ b=(c-1)/(c+1)\), and \(P=I-bK\).
Then \(P\) is invertible and
\begin{equation}\label{congr}
 P^*\bigl[cH-I-(c^2-1)N^2\bigr]P\le(1-b)^2(H-I).
\end{equation}
\end{lem}
\begin{proof}
Use the real inner product \((x,y)=\Rea\langle x,y\rangle\).
For a vector \(u\), put
\[
 v=Ku,\quad w=K^2u,\quad e=Pu=u-bv,\quad m=Ne,\quad
 h=(1-b)^{-1}.
\]
Since \(u=e+bv\), completing a square in the \(N\)-form gives
\begin{align*}
 (Hu,u)&=2(m,v)+2b(Nv,v)\\
 &=2c(m,v)-2bh^2(m,e)+2b\bigl(N(v-he),v-he\bigr).
\end{align*}
Here \(1+2bh=c\) and \(v-he=h(v-u)\). Also
\((He,e)=2(m,v-bw)\).
Consequently the quadratic form of the right side of \eqref{congr}
minus its left side equals
\begin{align}
 &2b\bigl(N(v-u),v-u\bigr)
 +(c^2-1)\left\|m-\frac{Tu}{c^2-1}\right\|^2 \notag\\
 &\hspace{16mm}+\|e\|^2-(1-b)^2\|u\|^2-\frac{\|Tu\|^2}{c^2-1},
 \qquad T=(c-1)K+b(I-cK^2).                         \label{square}
\end{align}
In collecting the coefficient of \(v\) we used
\(c[1-(1-b)^2]-b^2=c-1\).
The first two terms are nonnegative. Since \(v\) is orthogonal to
both \(u\) and \(w\) in the real inner product, the second line
is the quadratic form of \(r(-K^2)\), where
\begin{align*}
 r(s)
 &=1+b^2s-(1-b)^2-\frac{(c-1)^2s+b^2(1+cs)^2}{c^2-1}\\
 &=\frac b4(1-s)\bigl[7-2b-b^2+(1+b)^2s\bigr].
\end{align*}
This is nonnegative on \([0,1]\), which contains the spectrum of
\(-K^2=K^*K\). Finally \(b\|K\|<1\) gives invertibility.
\end{proof}

\subsection*{Counting above a strict threshold}
For self-adjoint \(S\), write \(\nt(S)\) for the dimension of the
positive spectral subspace, counting any infinite dimension as
\(\infty\). The condition \(\nt(S)\ge j\) is equivalent to strict
positivity of the form on some \(j\)-dimensional subspace. Indeed,
if the positive spectral subspace has smaller dimension, any such
subspace meets the nonpositive spectral subspace nontrivially.
It follows that \(\nt\) is invariant under invertible congruence
and monotone in the operator order.

For \(d\ge0\) and a bounded operator \(L\), one has
\begin{equation}\label{rank}
 s_j(L)>d\quad\Longleftrightarrow\quad
 \dim\ran\mathbf1_{(d,\infty)}(|L|)\ge j .
\end{equation}
If the projection has rank less than \(j\), multiplying \(L\)
on the right by this projection gives an approximation with error
at most \(d\). Otherwise choose a \(j\)-dimensional subspace of
its range. On its compact unit sphere, \(\|Lx\|\) has minimum
strictly above \(d\). Every map of rank less than \(j\)
annihilates some vector on that sphere.

For \(\mathcal B(L)=\bigl(\begin{smallmatrix}0&L\\L^*&0\end{smallmatrix}\bigr)\)
we thus have
\begin{equation}\label{block}
 \nt(\mathcal B(L)-dI)=\#\{j:s_j(L)>d\}.
\end{equation}
In fact if \(L=V|L|\), the maps
\(x\mapsto(\pm Vx,x)/\sqrt2\) on \((\ker L)^\perp\) identify
the two nonzero spectral parts with \(\pm|L|\) on that subspace.
The remaining summand is zero.

\begin{proof}[Proof of \eqref{term}]
Set
\[
 M=A\oplus B,\qquad
 K=\begin{pmatrix}0&X\\-X^*&0\end{pmatrix},\qquad
 H_0=MK-KM=\mathcal B(D).
\]
For \(y\ne0\) and \(d>0\) put \(c=\sqrt{1+y^2d^2}\) and
\(R=(I+y^2M^2)^{-1/2}=R_A\oplus R_B\).
Use Lemma~\ref{cong} with \(N=M/d\). Congruence by \(R\)
and multiplication by \(d/c\) give the equality in
\begin{align*}
 \nt(RH_0R-(d/c)I)
   &=\nt(cH_0/d-I-y^2M^2)\\
   &\le \nt(H_0/d-I).
\end{align*}
The upper right block of \(RH_0R\) is \(R_A D R_B\).
The polar decompositions of the two resolvents in \eqref{Y}
place a unitary on either side of this block, since each
resolvent is normal. By \eqref{block},
\[
 \#\{j:s_j(Y_{\ii y})>d/c\}\le\#\{j:d_j>d\}.
\]
For \(d=d_j>0\) the right side is at most \(j-1\), including
at repeated values. If \(d_j=0\), then \(D\) has rank less than
\(j\) and the invertible factors in \eqref{Y} preserve that rank.
At \(y=0\) there is equality.
\end{proof}

\section{Analytic determinants}

A \(k\)-frame is an isometry from \(\C^k\) into a Hilbert space.
Let \(U,V\) range over \(k\)-frames in the target and source of \(L\),
respectively, assuming both dimensions are at least \(k\). Then
\begin{align}
 \sup_{U,V}|\det(U^*LV)| &= \prod_{j=1}^k s_j(L),
 \label{detframe}\\
 \sup_{U,V}|\operatorname{tr}(U^*LV)| &= \KF{L}.
 \label{trframe}
\end{align}
Indeed compression decreases each approximation number, by
compressing the approximants. If \(s_k(L)>0\), choose
\(0<\eps<s_k(L)\). The spaces
\(\ran\mathbf1_{(s_j(L)-\eps,\infty)}(|L|)\) increase with \(j\)
and have dimension at least \(j\). Choose the columns of \(V\)
successively so that the first \(j\) lie in the \(j\)th space.
Take \(U\) onto \(\ran(LV)\). On the first \(j\) coordinate directions
together, \(U^*LV\) is bounded below by \(s_j(L)-\eps\), so its
\(j\)th singular value is at least this large. This proves
\eqref{detframe} by taking \(\eps\downarrow0\).
For \eqref{trframe} rotate one frame by a unitary from the
finite polar decomposition to realize the trace norm.
If \(s_k(L)=0\), the determinant vanishes and singular frames
for the finite rank part can be extended by zero directions.
Thus \eqref{trframe} gives the triangle inequality. If \(k\) exceeds
either dimension, the sum stops at the smaller dimension since all
remaining terms vanish.

\begin{proof}[Proof of \eqref{prod}]
If \(d_k=0\), both sides vanish by \eqref{Y}. Otherwise fix
\(k\)-frames \(U,V\) and form
\[
 \Phi(z)=\det(U^*Y_zV)\prod_{j=1}^k\frac{1+zd_j}{d_j}.
\]
This scalar function is holomorphic for \(\Rea z>0\) and
continuous up to the imaginary axis. By \eqref{detframe}
and \eqref{term}, \(|\Phi(\ii y)|\le1\) for every real \(y\).
Each resolvent in \eqref{Y} has norm at most one on the closed
half-plane. Hence \(|\Phi(z)|\le C_k(1+|z|)^k\) there.
For fixed \(\eps>0\), apply the maximum modulus principle on
right half-disks to
\[
 \frac{\Phi(z)}{(1+\eps z)^{k+1}} .
\]
On the diameter the modulus is at most one. On the semicircle
of radius \(r\) it tends uniformly to zero as \(r\to\infty\),
since \(|1+\eps z|\ge\eps r\). Letting first \(r\to\infty\)
and then \(\eps\downarrow0\) gives \(|\Phi(z)|\le1\).
Equation~\eqref{detframe} now proves the assertion.
\end{proof}

\begin{cor}\label{power}
For \(\Rea z\ge0\), \(p>0\), and \(k\ge1\),
\begin{equation}\label{pn}
 \sum_{j=1}^k s_j(Y_z)^p
 \le \sum_{j=1}^k \left(\frac{d_j}{|1+zd_j|}\right)^p.
\end{equation}
\end{cor}
\begin{proof}
The scalar map \(x\mapsto x/|1+zx|\) is increasing on
\([0,\infty)\), as follows by differentiating its square.
Truncate \(k\) at the last positive term if a common zero tail
occurs. The all-zero case is immediate. Let \(u_j,v_j\) be the logarithms
of the summands on the two sides. They are decreasing and
\eqref{prod} compares all their partial sums. Thus for each \(s\in\R\),
\[
 \sum_{j=1}^k(u_j-s)_+
 =\max_{0\le m\le k}\sum_{j=1}^m(u_j-s)
 \le \sum_{j=1}^k(v_j-s)_+ .
\]
Integration against \(\ee^s\dd s\) proves \eqref{pn} since
\(\int_{-\infty}^x (x-s)\ee^s\dd s=\ee^x\).
\end{proof}

For \(p=1,\ z=t>0,\ A=B=M,\ X=K\) with \(K\) a skew-adjoint
contraction, \eqref{pn} gives precisely \cite[Eq.~(6.1)]{L}.
In particular the matrix case at \(t=1\) suffices for the
reduction in \cite[Proposition~6.2]{L}.

\section{Integration of the kernels}\label{integrate}

\begin{proof}[Proof of Theorem~\ref{main}]
Replace \(A,B\) by \(A-aI,B-aI\), \(X\) by \(X/\nu\),
and \(f\) by \(F(x)=f(a+x)-f(a)\).
In the resulting notation \(A,B\ge0,\ \|X\|=1\), and \(d_j\)
is the original \(j\)th approximation number divided by \(\nu\).

The positive integral representation for operator monotone
functions \cite[Theorem~1.2]{Ch} gives
\begin{equation}\label{loew}
 F(x)=\int_{[0,\infty)}g_t(x)\dd\sigma(t),
 \qquad \int_{[0,\infty)}\frac{\dd\sigma(t)}{1+t}<\infty .
\end{equation}
Indeed the representation on \([0,1]\) uses a finite measure
\(\mu\) and the kernels \(x/[(1-u)x+u]\) for \(x>0\).
Continuity at zero and \(F(0)=0\) exclude a mass at \(u=0\).
Push \(u^{-1}\dd\mu(u)\) forward by \(t=(1-u)/u\).
An atom at \(t=0\) gives the linear term.

For \(0\le x\le R\) we have \(0\le g_t(x)\le\max(1,R)/(1+t)\).
Thus \eqref{loew} holds in operator norm under bounded positive
functional calculus. Since \(\KF{T}\le k\|T\|\), the triangle
inequality and Corollary~\ref{power} with \(p=1\) give
\begin{align*}
 \KF{F(A)X-XF(B)}
 &\le\int_{[0,\infty)}\KF{Y_t}\dd\sigma(t)\\
 &\le\int_{[0,\infty)}\sum_{j=1}^k g_t(d_j)\dd\sigma(t)
 =\sum_{j=1}^k F(d_j).
\end{align*}
The constant \(f(a)\) cancels in the difference. Restoring the
factor \(\nu\) gives \eqref{mainineq}.
\end{proof}

\newpage
\section{Limits of the comparison}\label{limits}

\begin{ex}[A second singular value on the positive real axis]
Take
\[
 A=\operatorname{diag}(1,0),\quad B=\operatorname{diag}(1/16,0),
 \qquad X=\frac1{17}\begin{pmatrix}16&2\\4&0\end{pmatrix}.
\]
Then \(\|X\|^2\le276/289<1\) and
\[
 D=\frac1{17}\begin{pmatrix}15&2\\-1/4&0\end{pmatrix},\qquad
 Y_1=\frac1{17}\begin{pmatrix}120/17&1\\-4/17&0\end{pmatrix}.
\]
In particular, \eqref{Y} multiplies the first row of \(D\) by \(1/2\)
and the first column by \(16/17\).
Put \(p=19434/10^7,\ q=19403/10^7\).
For a real two-by-two matrix \(L\) use
\(\det(L^*L-uI)=u^2-u\|L\|_{\rm F}^2+\det(L)^2\).
Substitution gives
\[
 \det(D^*D-p^2 I)<0,\qquad
 \det(Y_1^*Y_1-q^2 I)>0,\qquad (Y_1^*Y_1)_{11}>q^2 .
\]
Hence \(d_2<p\) and \(s_2(Y_1)>q\), whereas
\[
 q-\frac p{1+p}=\frac{33538951}{50097170000000}>0.
\]
Thus \(s_2(Y_1)>g_1(d_2)\). The violation persists upon replacing
\(X\) by \(X/\|X\|\) since \(g_1(rx)\le r g_1(x)\) for \(r\ge1\).
The product still satisfies \eqref{prod}. Indeed
\(|\det Y_1/\det D|=8/17\), while
\(d_1\le\|D\|_{\rm F}<1\) and \(d_2<p<1/16\). Hence
\((1+d_1)(1+d_2)<17/8\).
\end{ex}

\goodbreak
\begin{ex}[A product after integration]
Let \(X=I_2\) and take
\[
 A=\begin{pmatrix}1&1\\1&2\end{pmatrix},\qquad
 B=\begin{pmatrix}0&0\\0&1\end{pmatrix},\qquad f(x)=\sqrt x .
\]
Then \(A-B\) has rank one, but \(A^{1/2}=(A+I)/\sqrt5\)
and \(\det(A^{1/2}-B^{1/2})=1-2/\sqrt5>0\).
The product of the first two singular values on the left is
positive while that for \(f(|A-B|)\) vanishes.
\end{ex}

\begin{rem}
Equality in \eqref{mainineq} need not produce an extremizing
eigenvector. Take \(A=\operatorname{diag}(1-1/j)_{j\ge1}\)
on \(\ell^2\), \(B=0\), \(X=I\), and \(a=0\).
Every \(s_j(A)\) equals one by \eqref{rank}, although one is not
an eigenvalue. Both sides of \eqref{mainineq} equal
\(k[f(1)-f(0)]\) by continuity and \eqref{rank}.
\end{rem}

\subsection*{Verification}
The proof is analytic. The programs in \texttt{anc/} check the opening
example, expand the congruence in the free algebra in two independent
ways, test rational inertia examples and verify both computations in
Section~\ref{limits}. Run \texttt{python3 anc/run.py} to reproduce
the checks recorded in \texttt{anc/verification.txt}.

\newpage
\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected this result for the Complex Geometry of Integers series.

OpenAI's ChatGPT and Codex assisted with mathematical development, proof review, comparison with earlier work, verification code, computations and manuscript preparation. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\emph{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.


\begin{thebibliography}{9}
\raggedright
\bibitem{A}
F.~Alderliefste (coordinator),
\emph{The commutator inequality
\(\|[f(a),x]\|\le f(\|[a,x]\|)\) for operator monotone functions.
A proof of conjectures of Pedersen and Herrera},
\href{https://hexagonmath.org/abs/2612.06703v1}{Hexagon 2612.06703v1}
(2026), Section~6.1.
\bibitem{Ch}
P.~Chansangiam,
\emph{Integral representations and decompositions of operator monotone
functions on the nonnegative reals}, \arxiv{1304.7936v1} (2013).
\bibitem{C}
M.~J.~Colbrook, \emph{Sharp fractional-power intertwining inequalities},
AIM Problem 897 (2026),
\href{https://github.com/MColbrook/AIM/blob/b2ec0fac559f532fc0ed04fce81deea0ce07c68b/research/solutions/897-fractional-power-intertwining/aim897.pdf}{revision b2ec0fa}.
\bibitem{H}
D.~Herrera, \emph{On the commutator modulus of continuity for operator
monotone functions}, \arxiv{2311.17448v1} (2023).
\bibitem{L}
M.~Lazarevi\'c,
\emph{Weak majorization and sharp commutator inequalities for powers
of positive operators}, \arxiv{2612.47149v1} (2026).
\end{thebibliography}
\end{document}